\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Exterior powers of semistable Hermitian lattices of rank five},pdfauthor={Yan Ru Pei},pdfkeywords={Arakelov geometry, Hermitian lattices, Euclidean lattices, exterior powers, semistability, maximal slope, Andre question, Hilbert-Mumford criterion, Kempf-Ness theorem, genus one models}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\cO}{\mathcal O}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\HN}{\mathrm{HN}}
\newcommand{\meanv}{\operatorname{mean}_v}
\newcommand{\mumax}{\mu_{\max}}
\newcommand{\mumin}{\mu_{\min}}
\newcommand{\bS}{\mathbf S}

\title{Exterior powers of semistable Hermitian lattices of rank five}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24708330}{DOI 10.5281/zenodo.24708330}}}

\begin{document}
\maketitle

\begin{abstract}
Let $U$ be a semistable Hermitian lattice of rank $5$ over the ring of integers of a number field, with the Gram-determinant metrics on its exterior powers. We prove that $\wedge^2U$ and $\wedge^3U$ are semistable. With the cases known before, this answers André's question on exterior powers of semistable Hermitian lattices affirmatively in every rank at most $5$. Consequently $\mumax(\wedge^cU)=p_U(c)$, where $p_U$ is the canonical polygon, for every lattice $U$ whose canonical quotients have rank at most $5$, and for such $U$ the maximal slope of every Weyl-module lattice $L_\nu(U)$ is at most $p_U(\nu)$. The proof has two parts. Following Chen and Yuan's proof of Bost's conjecture, an instability-filtration argument reduces the semistability of $\wedge^cU$ in rank $\delta$, given the ranks below $\delta$, to the inequality $\deg F\le\frac{c\rk F}{\delta}\deg U$ for the saturated submodules $F\subseteq\wedge^cU$ that are semistable for $\SL(U)$ in the sense of geometric invariant theory; this reduction holds in every rank. In rank $5$ we prove these inequalities, with explicit constants, by bounding integral invariants of $\SL_s\times\SL_5$ on $s$-dimensional subspaces of $\wedge^2$ at orthonormal frames: the determinants of two equivariant maps of Koszul type for $s=3,4$, and Fisher's invariants of genus-one models of degree five for $s=5$, through a Kempf--Ness comparison with the Hesse family. Equality occurs for the coordinate pentagon in $\wedge^2\Z^5$.
\end{abstract}

\section{Results}\label{sec:results}

Let $E$ be a number field of degree $N$, with ring of integers $\cO$ and set $V$ of Archimedean places; for a function of $v\in V$, $\meanv$ denotes its average with the weights $[E_v:\R]/N$. A \emph{lattice over $\cO$} (Hermitian vector bundle over $\operatorname{Spec}\cO$) is a finitely generated projective $\cO$-module $U$ with a positive definite symmetric or Hermitian form $h_v$ on $U_v=U\otimes E_v$ for each $v\in V$. Submodules, quotients, duals and tensor products carry the induced metrics, and exterior powers the Gram-determinant metric $\|x_1\wedge\dots\wedge x_c\|_v^2=\det h_v(x_a,x_b)$ \cite[Definition~10.3]{ant26p1}. We use the normalized degree, the slope $\mu=\deg/\rk$, the maximal and minimal slopes $\mumax$, $\mumin$ (over saturated submodules and quotients), and semistability, $\mumax(U)=\mu(U)$, of \cite[Definition~10.4]{ant26p1}. A lattice $U$ of rank $\delta$ has a canonical (Harder--Narasimhan) filtration whose quotients are semistable, with strictly decreasing slopes, and a canonical polygon $p_U\colon[0,\delta]\to\R$ \cite[Corollary~10.8, Definition~10.9]{ant26p1}; for semistable $U$, $p_U(c)=c\mu(U)$. These are the conventions of \cite{pei26}.

\paragraph{André's question.} André asked whether the exterior and symmetric powers of a semistable Hermitian lattice are semistable \cite[Section~3.5, Question~1]{andre11}. The symmetric half fails for the quotient metric \cite[Remarque~6.4]{gr13}. For the exterior half, let $D(r,e)$, for $r\ge1$ and $0\le e\le r$, be the supremum of $\mumax(\wedge^e\Gamma)-e\mu(\Gamma)$ over the semistable lattices $\Gamma$ of rank $r$ over $\cO$ \cite[Section~3]{pei26}; the question asks whether $D(r,e)=0$. Gaudron and Rémond proved $\mumax(\wedge^\ell M)\le\ell\,\mumax(M)+\frac12\ln\frac{n!}{(n-\ell)!}$ for Hermitian adelic vector bundles $M$ of rank $n$ \cite[Théorème~7.1]{gr13}, and that the exterior powers of the root lattices $A_n$ are semistable \cite[Proposition~7.2]{gr13}. After Chen and Yuan proved that tensor products of semistable Hermitian adelic vector bundles are semistable \cite[Theorem~1.2]{chenyuan26}, Bost's conjecture, we showed that $D(r,e)\le\frac12\ln\min(e!,(r-e)!)$, and that $D(r,e)=0$ if $r\le4$ or $e\in\{0,1,r-1,r\}$ \cite[Proposition~11]{pei26}; the case $(r,e)=(4,2)$ rests on an isotropy argument of Coulangeon \cite[Corollary~4.3]{cou23}, as in \cite[Remark~25.18]{ant26p1}. We noted there that the question remained open for $r\ge5$ and $2\le e\le r-2$ \cite[Section~5]{pei26}. The first of these cases is settled here.

\begin{theorem}\label{thm:main}
Let $U$ be a semistable lattice of rank $5$ over $\cO$. Then $\wedge^2U$ and $\wedge^3U$ are semistable: $\mumax(\wedge^2U)=2\mu(U)$ and $\mumax(\wedge^3U)=3\mu(U)$. Equivalently, $D(5,2)=D(5,3)=0$.
\end{theorem}

Together with \cite[Proposition~11]{pei26}, $D(r,e)=0$ for all $r\le5$ and $0\le e\le r$: André's question on exterior powers has an affirmative answer in every rank at most $5$.

\paragraph{Maximal slopes.} For a shape $\nu=\sum_ga_g\omega_g$ (a partition with $a_g$ columns of length $g$), let $L_\nu(U)$ be the Weyl-module lattice of \cite[Definition~15.10]{ant26p1}, the saturated submodule of $\bigotimes_g(\wedge^gU)^{\otimes a_g}$ spanned by the flag vectors, and $p_U(\nu)=\sum_ga_gp_U(g)$. The bound $\mumax(L_\nu(U))\le p_U(\nu)+\frac12\ln d(\nu)$ of \cite[Theorem~25.1(a)]{ant26p1} led there to two questions \cite[Remark~25.20]{ant26p1}: (Q1) whether $\mumax(\wedge^cU)=p_U(c)$ always holds, and (Q2) whether $d(\nu)$ can be replaced by $\rk L_\nu(U)$; see \cite[Section~1]{pei26}.

\begin{corollary}\label{cor:slopes}
\emph{(a)} For every lattice $U$ of rank $\delta\le5$ over $\cO$ and every $0\le c\le\delta$, $\mumax(\wedge^cU)=p_U(c)$.
\emph{(b)} Let $U$ be a lattice over $\cO$, of any rank, whose canonical quotients all have rank at most $5$. Then $\mumax(\wedge^cU)=p_U(c)$ for $0\le c\le\rk U$, and $\mumax(L_\nu(U))\le p_U(\nu)$ for every shape $\nu$, with equality if every column length of $\nu$ is the rank of a term of the canonical filtration.
\end{corollary}

So (Q1) and (Q2) have affirmative answers in rank at most $5$, the latter without an error term; in rank at most $4$ this was \cite[Corollary~2 and Theorem~3(c)]{pei26}. The proof of Theorem~\ref{thm:main} has two parts, stated next; the first holds in every rank.

\paragraph{Numerical semistability.} Let $U$ be a lattice of rank $\delta$ over $\cO$, $1\le c\le\delta-1$, $W=\wedge^cU$, and $F\subseteq W$ a saturated submodule of rank $s$ with $0<s<\rk W$. A filtration $T$ of $U_E$ is given by a basis $(b_1,\dots,b_\delta)$ of $U_E$ and real weights $y_1,\dots,y_\delta$; it is \emph{normalized} if $\sum_jy_j=0$. Its exterior power $\wedge^cT$ is the filtration of $W_E$ with the adapted basis $b_S=\bigwedge_{j\in S}b_j$ and the weights $y_S=\sum_{j\in S}y_j$, $S$ running over the $c$-subsets of $\{1,\dots,\delta\}$, and $\wt((\wedge^cT)_{F_E})$ denotes the sum of the weights of the filtration it induces on $F_E$ (Section~\ref{sec:filt}). We call $F$ \emph{numerically unstable} if $\wt((\wedge^cT)_{F_E})>0$ for some normalized filtration $T$ of $U_E$, and \emph{numerically semistable} otherwise. By the Hilbert--Mumford criterion in Kempf's rational form, $F$ is numerically semistable if and only if some homogeneous $\SL_s\times\SL_\delta$-invariant polynomial of positive degree does not vanish at the matrix of $F_E\subseteq W_E$ (Lemma~\ref{lem:hm}); that is, the point $F_E$ of the Grassmannian of $s$-planes in $W_E$, with its Plücker embedding, is semistable for $\SL(U_E)$ in the sense of geometric invariant theory.

\begin{theorem}[geometric inequalities in rank five]\label{thm:gi}
Let $U$ be a lattice of rank $5$ over $\cO$, not necessarily semistable, and $F\subseteq\wedge^2U$ a saturated submodule of rank $s$, $0<s<10$.
\begin{enumerate}
\item[(a)] If $s\in\{1,2,8,9\}$, then $F$ is numerically unstable.
\item[(b)] If $s=3$ and $F$ is numerically semistable, then $\deg F\le\frac65\deg U-\kappa_3$, where $\kappa_3=\frac32\ln\frac54=0.3347\ldots$
\item[(c)] If $s=4$ and $F$ is numerically semistable, then $\deg F\le\frac85\deg U-\kappa_4$, where $\kappa_4=\ln\frac{25}{18}-\frac1{10}\ln\frac{6^6\cdot12^2}{2^{20}}=0.1427\ldots$
\item[(d)] If $s=5$ and $F$ is numerically semistable, then $\deg F\le2\deg U$; and $\deg F\le2\deg U-\frac5{12}\ln\frac{64}{43}$ if $\Delta(A_F)\ne0$, where $\Delta$ is Fisher's discriminant of genus-one models of degree~$5$ (Section~\ref{sec:inv}).
\item[(e)] If $s\in\{6,7\}$ and $F$ is numerically semistable, then $\deg F\le\frac{2s}5\deg U-\kappa_{10-s}$.
\end{enumerate}
Equality holds in~(d) for $E=\Q$, $U=\Z^5$ with the standard metric, and $F$ spanned by $e_1\wedge e_2$, $e_2\wedge e_3$, $e_3\wedge e_4$, $e_4\wedge e_5$, $e_5\wedge e_1$, which is numerically semistable.
\end{theorem}

In particular $\deg F\le\frac{2\rk F}5\deg U$ for every numerically semistable saturated $F\subseteq\wedge^2U$. The bound~(d) is attained, while~(b), (c) and~(e) are stronger by the positive constants $\kappa_3$, $\kappa_4$.

\begin{proposition}[reduction, any rank]\label{prop:red}
Let $\delta\ge2$ and $1\le c\le\delta-1$. Assume:
\begin{enumerate}
\item[(H$_{<\delta}$)] for every semistable lattice $\Gamma$ over $\cO$ of rank $r<\delta$ and every $0\le e\le r$, $\wedge^e\Gamma$ is semistable;
\item[(GI$_{\delta,c}$)] for every lattice $U$ of rank $\delta$ over $\cO$ and every numerically semistable saturated submodule $F\subseteq\wedge^cU$, $\deg F\le\frac{c\rk F}\delta\deg U$.
\end{enumerate}
Then $\wedge^cU$ is semistable for every semistable lattice $U$ of rank $\delta$ over $\cO$.
\end{proposition}

Theorem~\ref{thm:main} is Proposition~\ref{prop:red} for $(\delta,c)=(5,2)$, with (H$_{<5}$) from \cite[Proposition~11]{pei26} and (GI$_{5,2}$) from Theorem~\ref{thm:gi}, together with duality for $\wedge^3$. The interest of Proposition~\ref{prop:red} is that it removes the numerically unstable submodules, for which no inequality of the form (GI) can be expected without semistability of $U$, and leaves a problem about $\SL_\delta$-semistable points of Grassmannians, where invariant theory applies.

\paragraph{Method and credits.} The proof of Proposition~\ref{prop:red} (Section~\ref{sec:red}) is the argument by which Chen and Yuan complete the proof of their Theorem~1.2 \cite[Section~7]{chenyuan26}: a quotient of $\wedge^cU$ by a numerically unstable submodule has a filtration of $U_E$ minimizing a normalized weight, and a first-variation computation along the canonical filtrations of the graded pieces shows that its slope is at least $c\mu(U)$. We replace the tensor product of two bundles under the product of their special linear groups by $\wedge^cU$ under $\SL(U)$. The graded pieces of $\wedge^cU$ along a flag are orthogonal sums of tensor products of exterior powers of smaller rank (Lemma~\ref{lem:graded}), which are semistable by (H$_{<\delta}$) and \cite[Theorem~1.2]{chenyuan26}. A minimizing filtration is found by a finite-chart argument, as in \cite[Theorem~5.4.3]{cm20} for tensor products; no uniqueness is needed. The numerically semistable submodules are treated with the Hilbert--Mumford criterion over $E$ in Kempf's form \cite{kempf76,kempf78} and a product-formula inequality for integral invariants (Lemma~\ref{lem:ineq}). In rank $5$ the invariants are the determinants of two equivariant maps of Koszul type for $s=3,4$, bounded by Hadamard's inequality, and for $s=5$ Fisher's invariants $c_4$, $c_6$, $\Delta$ of genus-one models of degree~$5$ \cite{fisher08}, bounded through their restriction to the Hesse family \cite{fisher13} and the Kempf--Ness theorem \cite{kn79}. Five finite facts are checked by exact computation (Appendix~\ref{app:cert}).

\paragraph{What is new.} To our knowledge, Theorems~\ref{thm:main} and~\ref{thm:gi}, Proposition~\ref{prop:red}, and Corollary~\ref{cor:slopes} beyond canonical quotients of rank~$4$ are new. We did not find them in \cite{andre11,gr13,cou23,ant26p1,chenyuan26,pei26}, nor in arXiv titles and abstracts through November~30, 2026.

\paragraph{What is open.} André's question for exterior powers remains open in rank $\delta\ge6$, first for $(\delta,c)=(6,2)$ and $(6,3)$. By Proposition~\ref{prop:red} and induction on $\delta$ it reduces to the inequalities (GI$_{\delta,c}$), and by Lemma~\ref{lem:ineq} these follow from integral invariants of sup-norm at most $1$ on orthonormal frames, one not vanishing at each numerically semistable $F$. Section~\ref{sec:open} records what we know about this and about the invariant-lattice route suggested in \cite[Section~5]{pei26}.

\section{Filtrations and exterior powers}\label{sec:filt}

\paragraph{Filtrations.} Let $A$ be an $E$-vector space of dimension $r\ge1$. A \emph{filtration} $T$ of $A$ is given by a basis $b=(b_1,\dots,b_r)$ of $A$ with real weights $y=(y_1,\dots,y_r)$, two such data being identified when the subspaces $T^\gamma=\operatorname{span}\{b_j:y_j\ge\gamma\}$ agree for all $\gamma\in\R$; we write $T=T_{b,y}$ and call $b$ \emph{adapted} to $T$. The multiset of weights depends only on $T$. Put $e(T)=\frac1r\sum_jy_j$ and $\|T\|^2=\frac1r\sum_jy_j^2$; $T$ is \emph{normalized} if $e(T)=0$ and \emph{trivial} if all its weights vanish. A subspace $C\subseteq A$ carries the induced filtration $(T_C)^\gamma=C\cap T^\gamma$, and a quotient $A\to B$ the quotient filtration, $(T_B)^\gamma$ being the image of $T^\gamma$. Write $\wt(T)$ for the sum of the weights of $T$; then $\wt(T_C)+\wt(T_{A/C})=\wt(T)$ (take a basis of $A$ adapted to $T$ that contains a basis of each $C\cap T^\gamma$ modulo $C\cap T^{>\gamma}$).

\begin{lemma}\label{lem:greedy}
Let $(x_S)_{S\in\Sigma}$ be a finite family spanning an $E$-vector space $B$, with real weights $(w_S)$, and let $B^\gamma=\operatorname{span}\{x_S:w_S\ge\gamma\}$. Then the sum of the weights of the filtration $(B^\gamma)$ is the maximum of $\sum_{S\in\mathfrak B}w_S$ over the subfamilies $\mathfrak B\subseteq\Sigma$ for which $(x_S)_{S\in\mathfrak B}$ is a basis of $B$.
\end{lemma}

\begin{proof}
Choosing vectors greedily in decreasing order of weight gives a basis $\mathfrak B_0$ adapted to $(B^\gamma)$, whose weight sum is the sum of the weights of the filtration. For any basis $\mathfrak B$ and any $\gamma$, the number of $S\in\mathfrak B$ with $w_S\ge\gamma$ is at most $\dim B^\gamma$, the corresponding number for $\mathfrak B_0$; summing over the thresholds (Abel summation) gives $\sum_{S\in\mathfrak B}w_S\le\sum_{S\in\mathfrak B_0}w_S$.
\end{proof}

If $T=T_{b,y}$ is a filtration of $U_E$, $\dim U_E=\delta$, and $1\le c\le\delta$, the filtration $\wedge^cT$ of $\wedge^cU_E$ has the adapted basis $b_S=\bigwedge_{j\in S}b_j$ ($S$ a $c$-subset of $\{1,\dots,\delta\}$, in increasing order) and the weights $y_S=\sum_{j\in S}y_j$. It depends only on $T$: $(\wedge^cT)^\gamma$ is spanned by the products $x_1\wedge\dots\wedge x_c$ with $x_k\in T^{\gamma_k}$ and $\sum_k\gamma_k\ge\gamma$. If all weights of $T$ are increased by $a$, those of $\wedge^cT$, and of its induced and quotient filtrations, increase by $ca$. As $\wt(\wedge^cT)=\binom{\delta-1}{c-1}\wt(T)$, for normalized $T$, $F\subseteq W=\wedge^cU$ and $Q=W/F$ we have $\wt((\wedge^cT)_{F_E})>0$ if and only if $\wt((\wedge^cT)_{Q_E})<0$; so $F$ is numerically unstable if and only if some normalized $T$ gives $\wt((\wedge^cT)_{Q_E})<0$.

\paragraph{Graded pieces along flags.}

\begin{lemma}\label{lem:graded}
Let $G_1,\dots,G_h$ be lattices over $\cO$. For each $i$ let $0=G_{i,0}\subsetneq G_{i,1}\subsetneq\dots\subsetneq G_{i,\ell_i}=G_i$ be saturated submodules, $\Gamma_{ij}=G_{i,j}/G_{i,j-1}$ with the subquotient metrics, and $\nu_{i1}>\dots>\nu_{i\ell_i}$ real numbers. Let $0\le e_i\le\rk G_i$ and $M=\bigotimes_i\wedge^{e_i}G_i$. For an array $\varepsilon=(\varepsilon_{ij})$ of integers with $0\le\varepsilon_{ij}\le\rk\Gamma_{ij}$ and $\sum_j\varepsilon_{ij}=e_i$, put $w(\varepsilon)=\sum_{i,j}\varepsilon_{ij}\nu_{ij}$ and let $M(\varepsilon)\subseteq M$ be the image of $\bigotimes_i\bigotimes_j\wedge^{\varepsilon_{ij}}G_{i,j}$ under the wedge products. For $x\in\R$ let $M^x=\sum_{w(\varepsilon)\ge x}M(\varepsilon)$ and $M^{>x}=\sum_{w(\varepsilon)>x}M(\varepsilon)$. Then:
\begin{enumerate}
\item[(a)] the $M^x$ are saturated submodules of $M$, decreasing in $x$;
\item[(b)] for every $x$, wedge products of representatives induce an isometric isomorphism from the orthogonal direct sum $\bigoplus_{w(\varepsilon)=x}\bigotimes_{i,j}\wedge^{\varepsilon_{ij}}\Gamma_{ij}$ onto $M^x/M^{>x}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each $i$ choose a pseudo-basis $G_i=\bigoplus_k\mathfrak a_{ik}g_{ik}$ adapted to the flag, $G_{i,j}=\bigoplus_{k\le d_{ij}}\mathfrak a_{ik}g_{ik}$ (a saturated submodule is a direct summand \cite[proof of Lemma~10.5]{ant26p1}; proceed up the flag), and say that the indices $k\in(d_{i,j-1},d_{ij}]$ form block $j$. Then $M=\bigoplus_{\bS}\mathfrak a_{\bS}g_{\bS}$ over the tuples $\bS=(S_1,\dots,S_h)$, $S_i$ a set of $e_i$ indices, with $g_{\bS}=\bigotimes_i\bigwedge_{k\in S_i}g_{ik}$ and $\mathfrak a_{\bS}$ the product of the ideals; let $\varepsilon(\bS)_{ij}$ be the number of elements of $S_i$ in block $j$. The module $M(\varepsilon)$ is generated by products of elements of the $G_{i,j}$; expanding in the pseudo-basis shows that $M(\varepsilon)=\bigoplus\mathfrak a_{\bS}g_{\bS}$ over the $\bS$ obtained from some $\bS'$ with $\varepsilon(\bS')=\varepsilon$ by replacing indices by indices of the same or an earlier block, and for such $\bS$, $w(\varepsilon(\bS))\ge w(\varepsilon)$ because the $\nu_{ij}$ decrease in $j$. Hence $M^x=\bigoplus_{w(\varepsilon(\bS))\ge x}\mathfrak a_{\bS}g_{\bS}$, a direct summand; this proves (a), and $M^x/M^{>x}=\bigoplus_{w(\varepsilon(\bS))=x}\mathfrak a_{\bS}[g_{\bS}]$. As $\Gamma_{ij}=\bigoplus_{k\text{ in block }j}\mathfrak a_{ik}\bar g_{ik}$, the lattice $\bigotimes_{i,j}\wedge^{\varepsilon_{ij}}\Gamma_{ij}$ is $\bigoplus_{\varepsilon(\bS)=\varepsilon}\mathfrak a_{\bS}\bar g_{\bS}$, and the map of (b) sends $\mathfrak a_{\bS}\bar g_{\bS}$ onto $\mathfrak a_{\bS}[g_{\bS}]$; it is well defined because changing a representative in $G_{i,j}$ by an element of $G_{i,j-1}$ changes the product by an element of some $M(\varepsilon')$ with $w(\varepsilon')>w(\varepsilon)$. So it is bijective. At $v\in V$ choose for each $i$ an $h_v$-orthonormal basis $(f_{ik})$ of $G_{i,v}$ adapted to the flag (Gram--Schmidt). The $f_{\bS}$ are orthonormal in $M_v$, and $M^x_v$ is spanned by those with $w(\varepsilon(\bS))\ge x$, so $M^x_v/M^{>x}_v$, with the quotient metric, has the orthonormal basis $[f_{\bS}]$, $w(\varepsilon(\bS))=x$. The $\bar f_{ik}$, $k$ in block $j$, form an orthonormal basis of $\Gamma_{ij,v}$, whose metric is that of $G_{i,j-1,v}^\perp\cap G_{i,j,v}$; so the $\bar f_{\bS}$ with $\varepsilon(\bS)=\varepsilon$ form an orthonormal basis of $\bigotimes_{i,j}\wedge^{\varepsilon_{ij}}\Gamma_{ij,v}$, and the map sends $\bar f_{\bS}$ to $[f_{\bS}]$.
\end{proof}

For a lattice $M$ with canonical filtration $0=M_0\subsetneq\dots\subsetneq M_\ell=M$ and slopes $\mu_1>\dots>\mu_\ell$ of its quotients, put $\HN^x(M)=M_j$ for the largest $j$ with $\mu_j\ge x$ ($\HN^x(M)=0$ if $x>\mu_1$).

\begin{lemma}\label{lem:funct}
Let $f\colon M\to M'$ be an $\cO$-linear map of lattices with $\|f\|_v\le1$ for all $v\in V$. Then $f(\HN^x(M))\subseteq\HN^x(M')$ for all $x$.
\end{lemma}

\begin{proof}
Let $A=\HN^x(M)$ and $B=M'/\HN^x(M')$; we may assume both nonzero. By \cite[(10.3)]{ant26p1}, $\mumin(A)\ge x$, and the canonical quotients of $B$ are those of $M'$ of slope $<x$ \cite[Corollary~10.8(c)]{ant26p1}, so $\mumax(B)<x$. The composite $A\to M'\to B$ is $\cO$-linear of norm at most $1$ at every $v\in V$, hence zero by the slope inequality \cite[Lemma~10.6]{ant26p1}. So $f(A)\subseteq\HN^x(M')$.
\end{proof}

\begin{lemma}\label{lem:hncan}
In Lemma~\ref{lem:graded}, suppose that for each $i$ the flag $(G_{i,j})_j$ is the canonical filtration of $G_i$ and $\nu_{ij}=\mu(\Gamma_{ij})$, and that every lattice $\bigotimes_{i,j}\wedge^{\varepsilon_{ij}}\Gamma_{ij}$ occurring in~(b) is semistable. Then $\HN^x(M)=M^x$ for all $x$.
\end{lemma}

\begin{proof}
By (Tensor products) of \cite[Lemma~10.5]{ant26p1} and $\deg\wedge^e\Gamma=\binom{r-1}{e-1}\deg\Gamma$ for $\Gamma$ of rank $r$, the lattice $\bigotimes_{i,j}\wedge^{\varepsilon_{ij}}\Gamma_{ij}$ has slope $w(\varepsilon)$. An orthogonal direct sum of semistable lattices of slope $x$ is semistable of slope $x$ (\cite[Theorem~10.7(d)]{ant26p1}, applied to the chain of partial sums). So by Lemma~\ref{lem:graded} the distinct $M^x$ form a chain of saturated submodules whose quotients $M^x/M^{>x}$ are semistable of slopes $x$, strictly decreasing along the chain. By the uniqueness of the canonical filtration \cite[Corollary~10.8]{ant26p1} it is the canonical filtration, and $\HN^x(M)=M^x$.
\end{proof}

Under (H$_{<\delta}$) of Proposition~\ref{prop:red} and \cite[Theorem~1.2]{chenyuan26}, in the form \cite[Theorem~6]{pei26} for lattices over $\cO$, the hypothesis of Lemma~\ref{lem:hncan} holds whenever all $G_i$ have rank less than $\delta$: each $\wedge^{\varepsilon_{ij}}\Gamma_{ij}$ is then semistable, and so is their tensor product.

\section{The reduction: proof of Proposition~\ref{prop:red}}\label{sec:red}

Fix a lattice $U$ of rank $\delta$ over $\cO$, $1\le c\le\delta-1$, $W=\wedge^cU$, a saturated submodule $F\subseteq W$ with $0<\rk F<\rk W$, the quotient $q\colon W\to Q=W/F$, and $r_Q=\rk Q$. For a nontrivial normalized filtration $T$ of $U_E$ put
\[
\Theta(T)=\frac{\wt((\wedge^cT)_{Q_E})}{r_Q\,\|T\|}.
\]
In Lemma~\ref{lem:var} and the proof of Proposition~\ref{prop:red}, the letters $p_k,r_k$ (weights of basis vectors of $U_E$) and $a_j,b_j$ (weights of basis vectors of $Q_E$) are local notation.

\begin{lemma}\label{lem:min}
If $F$ is numerically unstable, $\Theta$ attains its minimum $c_0$ on the set of nontrivial normalized filtrations of $U_E$, and $c_0<0$.
\end{lemma}

\begin{proof}
Let $b$ be a basis of $U_E$ and $y\ne0$ a point of $\Delta=\{y\in\R^\delta:\sum_jy_j=0\}$. The filtration $(\wedge^cT_{b,y})_{Q_E}$ is $\gamma\mapsto\operatorname{span}\{q(b_S):y_S\ge\gamma\}$, so by Lemma~\ref{lem:greedy}
\[
\wt\bigl((\wedge^cT_{b,y})_{Q_E}\bigr)=\max_{\mathfrak B\in\mathcal B(b)}\sum_{S\in\mathfrak B}y_S,\qquad\mathcal B(b)=\{\mathfrak B:(q(b_S))_{S\in\mathfrak B}\text{ is a basis of }Q_E\},
\]
and $\|T_{b,y}\|^2=|y|^2/\delta$. Thus $\Theta(T_{b,y})=\theta_{\mathcal B(b)}(y)$, where $\theta_{\mathcal B}(y)=\sqrt\delta\max_{\mathfrak B\in\mathcal B}\sum_{S\in\mathfrak B}y_S/(r_Q|y|)$ depends on $b$ only through $\mathcal B(b)$, a nonempty set of $r_Q$-element sets of $c$-subsets of $\{1,\dots,\delta\}$. There are finitely many such sets $\mathcal B$; each $\theta_{\mathcal B}$ is continuous and homogeneous of degree $0$ on $\Delta\setminus\{0\}$, so it attains a minimum on the unit sphere of $\Delta$. Every nontrivial normalized filtration is a $T_{b,y}$. Hence the set of values of $\Theta$ is a finite union of sets each having a least element, and $\Theta$ attains its minimum, which is negative because $F$ is numerically unstable.
\end{proof}

\begin{lemma}[first variation]\label{lem:var}
Let $P$ be a nontrivial normalized filtration of $U_E$ with weights $t_1>\dots>t_h$ $(h\ge2)$, $U_i=U\cap P^{t_i}$ and $G_i=U_i/U_{i-1}$, so that $\rk G_i<\delta$. Let $(G_{i,j})_j$ be the canonical filtration of $G_i$, $\Gamma_{ij}$ its quotients and $\nu_{ij}=\mu(\Gamma_{ij})$, and assume that for all $e=(e_i)$ with $\sum_ie_i=c$ and $0\le e_i\le\rk G_i$ the lattice $M_e=\bigotimes_i\wedge^{e_i}G_i$ satisfies the hypothesis of Lemma~\ref{lem:hncan}. Let $b$ be a basis of $U_E$ adapted to the flag of the preimages $U_{i,j}\subseteq U_i$ of the $G_{i,j}$; give $b_k\in U_{i,j}\setminus U_{i,j-1}$ the weights $p_k=t_i$ and $r_k=\nu_{ij}$, and for $\varepsilon\ge0$ let $P(\varepsilon)=T_{b,p+\varepsilon r}$ and $N(\varepsilon)=\wt((\wedge^cP(\varepsilon))_{Q_E})/r_Q$. Then $N(\varepsilon)\le N(0)+\varepsilon\mu(Q)$ for all sufficiently small $\varepsilon>0$.
\end{lemma}

\begin{proof}
\emph{Step 1 (the quotient).} Let $\gamma_1>\dots>\gamma_m$ be the weights of $(\wedge^cP)_{Q_E}$, $Q^{(a)}=Q\cap q((\wedge^cP)^{\gamma_a})$, a chain of saturated submodules of $Q$, and $Q_a=Q^{(a)}/Q^{(a-1)}$. Choose a basis $(y_j)$ of $Q_E$ adapted to the flag obtained by refining $(Q^{(a)})$ by the preimages of the canonical filtrations of the $Q_a$; give $y_j$ the weights $a_j=\gamma_a$ and $b_j=$ the slope of the canonical quotient of $Q_a$ to which $y_j$ belongs. Then $\sum_ja_j=r_QN(0)$, and $\sum_jb_j=\sum_a\deg Q_a=\deg Q$ by (Additivity) of \cite[Lemma~10.5]{ant26p1}.

\emph{Step 2 (triangularity).} For a $c$-subset $S$ let $p_S=\sum_{k\in S}p_k$, $r_S=\sum_{k\in S}r_k$, and $e(S)_i$ the number of $k\in S$ with $p_k=t_i$; write $q(b_S)=\sum_jc_{jS}y_j$. As $b_S\in(\wedge^cP)^{p_S}$, $c_{jS}\ne0$ implies $a_j\ge p_S$. We claim:
\[
c_{jS}\ne0\text{ and }a_j=p_S\quad\Longrightarrow\quad b_j\ge r_S.
\]
Let $\gamma=p_S$; we may assume $\gamma=\gamma_a$ for some $a$. Apply Lemma~\ref{lem:graded} to the single lattice $U$ with the flag $(U_i)$, the weights $t_i$ and the exponent $c$: then $M^x=W\cap(\wedge^cP)^x$, and there is an isometric isomorphism from the orthogonal sum of the $M_e$, $w(e)=\gamma$, onto $M^\gamma/M^{>\gamma}$, under which the class of $b_S$ is the image of $\beta_S=\bigotimes_i\bigwedge_{k\in S,\,p_k=t_i}\bar b_k\in(M_{e(S)})_E$. By Lemma~\ref{lem:hncan} for $M_{e(S)}$, and the description of $M^x$ in the proof of Lemma~\ref{lem:graded} (valid over $E$ for any bases adapted to the flags), $\HN^x(M_{e(S)})_E$ is spanned by the products of the $\bar b_k$ of total $r$-weight at least $x$; so $\beta_S\in\HN^{r_S}(M_{e(S)})_E$. The map
\[
\varphi\colon M_{e(S)}\to M^\gamma/M^{>\gamma}\to Q^{(a)}/Q^{(a-1)}=Q_a
\]
induced by $q$ is $\cO$-linear with $\|\varphi\|_v\le1$ for all $v$: the first arrow is isometric onto a direct summand, and the second is induced by $q\colon M^\gamma\to Q^{(a)}$, which does not increase norms and maps $M^{>\gamma}$ into $Q^{(a-1)}$, between quotient metrics. By Lemma~\ref{lem:funct}, $\varphi(\beta_S)\in\HN^{r_S}(Q_a)_E$, which is spanned by the classes of the $y_j$ with $a_j=\gamma$ and $b_j\ge r_S$. As $\varphi(\beta_S)=\sum_{j:a_j=\gamma}c_{jS}[y_j]$, the claim follows.

\emph{Step 3.} There are finitely many pairs $(j,S)$. Let $g>0$ be the least positive value of $a_j-p_S$ ($g=1$ if there is none) and $R=\max_{j,S}|r_S-b_j|$. For $0<\varepsilon\le g/(R+1)$: if $c_{jS}\ne0$, then $p_S+\varepsilon r_S\le a_j+\varepsilon b_j$ (if $a_j>p_S$ because $\varepsilon(r_S-b_j)<g\le a_j-p_S$, and if $a_j=p_S$ by Step~2).

\emph{Step 4.} The $b_S$ form a basis adapted to $\wedge^cP(\varepsilon)$, with weights $p_S+\varepsilon r_S$. By Lemma~\ref{lem:greedy}, $r_QN(\varepsilon)$ is the maximum of $\sum_{S\in\mathfrak B}(p_S+\varepsilon r_S)$ over the $\mathfrak B$ for which $(q(b_S))_{S\in\mathfrak B}$ is a basis of $Q_E$. For such $\mathfrak B$ the square matrix $(c_{jS})_{j,\,S\in\mathfrak B}$ is invertible, so some bijection $\pi$ from $\mathfrak B$ onto the index set of the $y_j$ has $c_{\pi(S),S}\ne0$ for all $S\in\mathfrak B$. By Step~3, $\sum_{S\in\mathfrak B}(p_S+\varepsilon r_S)\le\sum_j(a_j+\varepsilon b_j)=r_QN(0)+\varepsilon\deg Q$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:red}]
Let $U$ be semistable of rank $\delta$ and slope $\mu$, and $W=\wedge^cU$, of slope $c\mu$. It suffices to show $\mu(Q)\ge c\mu$ for every quotient $Q=W/F$ by a saturated submodule $F$ with $0<\rk F<\rk W$: then $\deg F=\deg W-\deg Q\le c\mu\rk F$, and $W$ is semistable.

\emph{Case 1: $F$ is numerically semistable.} By (GI$_{\delta,c}$), $\deg F\le\frac{c\rk F}\delta\deg U=c\mu\rk F$.

\emph{Case 2: $F$ is numerically unstable.} By Lemma~\ref{lem:min} there is a nontrivial normalized filtration $P$ of $U_E$ with $\Theta(P)=c_0<0$ minimal. Scaling the weights of $P$ by a positive constant does not change $\Theta$, so we may assume $\|P\|=1$, and then $N(0)=c_0$ in the notation of Lemma~\ref{lem:var}. As $P$ is normalized and nontrivial it has $h\ge2$ weights, so every $G_i$ has rank less than $\delta$, and by (H$_{<\delta}$) and the end of Section~\ref{sec:filt} the hypothesis of Lemma~\ref{lem:var} holds. With $b,p,r$ as there, $\sum_kr_k=\sum_i\deg G_i=\deg U$, so $e(P(\varepsilon))=\varepsilon\mu$. Let $P(\varepsilon)^\circ=P(\varepsilon)-\varepsilon\mu$ be the normalized shift, with weights $p_k+\varepsilon r_k^\circ$, $r_k^\circ=r_k-\mu$. Then $\wt((\wedge^cP(\varepsilon)^\circ)_{Q_E})=r_Q(N(\varepsilon)-c\varepsilon\mu)$ and, as $\sum_kp_k=0$,
\[
\|P(\varepsilon)^\circ\|^2=1+2\varepsilon\beta+\varepsilon^2D,\qquad\beta=\frac1\delta\sum_kp_kr_k,\quad D=\frac1\delta\sum_k(r_k^\circ)^2\ge0.
\]
We have $\beta\le0$: with $d_i=\rk U_i$,
\[
\delta\beta=\sum_it_i\deg G_i=t_h\deg U+\sum_{i<h}(t_i-t_{i+1})\deg U_i\le\mu\Bigl(t_h\delta+\sum_{i<h}(t_i-t_{i+1})d_i\Bigr)=\mu\sum_kp_k=0,
\]
because $\deg U_i\le\mu d_i$ ($U$ is semistable) and $t_i-t_{i+1}>0$. For small $\varepsilon>0$ the filtration $P(\varepsilon)^\circ$ is nontrivial and normalized, so $\Theta(P(\varepsilon)^\circ)\ge c_0$, that is,
\[
N(\varepsilon)-c\varepsilon\mu\ \ge\ c_0(1+2\varepsilon\beta+\varepsilon^2D)^{1/2}\ \ge\ c_0(1+\varepsilon^2D),
\]
since $c_0<0$, $\beta\le0$ and $(1+\varepsilon^2D)^{1/2}\le1+\varepsilon^2D$. By Lemma~\ref{lem:var}, $N(\varepsilon)\le c_0+\varepsilon\mu(Q)$. Hence $\varepsilon(\mu(Q)-c\mu)\ge c_0D\varepsilon^2$, i.e.\ $\mu(Q)-c\mu\ge c_0D\varepsilon$ for all small $\varepsilon>0$, and $\mu(Q)\ge c\mu$.
\end{proof}

\begin{remark}\label{rem:red}
Only the following is used about the pair $(\wedge^c,\SL(U))$: the graded pieces of $\wedge^cU$ along a flag are orthogonal sums of tensor products of exterior powers of the graded pieces of $U$ (Lemma~\ref{lem:graded}). The semistability of $U$ enters only through $\beta\le0$.
\end{remark}

\section{Invariants and numerically semistable submodules}\label{sec:inv}

For integers $s,\delta,c$ let $X_s=\Hom(\Z^s,\wedge^c\Z^\delta)$, with coordinates the entries $a_{S,j}$ of the matrix $A$ of a map ($Af_j=\sum_Sa_{S,j}u_S$, with $f_j$ the standard basis of $\Z^s$, $S$ running over the $c$-subsets of $\{1,\dots,\delta\}$, and $u_S$ the standard basis of $\wedge^c\Z^\delta$); for $c=2$ we also write $A=(A_1,\dots,A_s)$, with $A_j$ the skew $\delta\times\delta$ matrix of $Af_j$. The group $\GL_s\times\GL_\delta$ acts by $(k,g)\cdot A=\wedge^cg\circ A\circ k^{-1}$. For a field $L\supseteq\Q$, $X_s(L)$ carries the same action, and $X_s(\C)$ the Hermitian norm $\|A\|^2=\sum|a_{S,j}|^2$, invariant under $\mathrm U(s)\times\mathrm U(\delta)$. We fix an embedding of an algebraic closure $\bar E$ of $E$ into $\C$, so that $X_s(E)\subseteq X_s(\C)$. An \emph{invariant} is a polynomial $p\in\C[X_s]$ invariant under $\SL_s(\C)\times\SL_\delta(\C)$; as invariance is a linear condition defined over $\Q$, the invariants of each degree are spanned by invariants with rational coefficients. For a lattice $U$ of rank $\delta$ and a saturated $F\subseteq\wedge^cU$ of rank $s$, bases of $U_E$ and of $F_E$ give the matrix $A_F\in X_s(E)$ of the inclusion $F_E\subseteq\wedge^cU_E$; other bases replace $A_F$ by some $(k,g)\cdot A_F$.

\begin{lemma}[characters]\label{lem:char}
Let $p$ be a nonzero invariant, homogeneous of degree $d$. Then $s\mid d$, $\delta\mid cd$, and
\[
p((k,g)\cdot A)=\det(k)^{-d/s}\det(g)^{cd/\delta}\,p(A)\qquad\text{for all }(k,g)\in\GL_s(\C)\times\GL_\delta(\C),\ A\in X_s(\C).
\]
If $p$ has rational coefficients, this identity holds over every field of characteristic $0$.
\end{lemma}

\begin{proof}
Scalars act by $(\lambda1_s,\mu1_\delta)\cdot A=\mu^c\lambda^{-1}A$, so $p((\lambda1_s,\mu1_\delta)\cdot A)=\lambda^{-d}\mu^{cd}p(A)$. The scalars in $\SL_s\times\SL_\delta$ fix $p\ne0$, so $\lambda^d=1$ whenever $\lambda^s=1$, and $\mu^{cd}=1$ whenever $\mu^\delta=1$; that is, $s\mid d$ and $\delta\mid cd$. As $\GL_s\times\GL_\delta$ is generated by scalars and $\SL_s\times\SL_\delta$, the identity follows. For rational $p$ it is an identity of regular functions on $\GL_s\times\GL_\delta\times X_s$ defined over $\Q$.
\end{proof}

Only homogeneity and invariance enter here; integrality plays no role. Hence the vanishing of an invariant at $A_F$ does not depend on the bases. The following is the Hilbert--Mumford criterion for $\SL_\delta$ acting on $\wedge^s(\wedge^c)$, in the form with a one-parameter subgroup defined over $E$.

\begin{lemma}[Hilbert--Mumford--Kempf]\label{lem:hm}
Let $U$ be a lattice of rank $\delta$ over $\cO$ and $F\subseteq\wedge^cU$ a saturated submodule of rank $s$, $0<s<\binom\delta c$.
\begin{enumerate}
\item[(a)] If $F$ is numerically semistable, some homogeneous invariant $p$ of positive degree, with coefficients in $\bar E$, has $p(A_F)\ne0$.
\item[(b)] If $F$ is numerically unstable, every homogeneous invariant of positive degree vanishes at $A_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Identify $U_E$ with $E^\delta$ by the chosen basis, and let $\eta=A_Ff_1\wedge\dots\wedge A_Ff_s\in\wedge^s(\wedge^cE^\delta)$, an $E$-rational vector. Suppose that every homogeneous $\SL_\delta(\bar E)$-invariant polynomial of positive degree on $\wedge^s(\wedge^c\bar E^\delta)$ vanishes at $\eta$, that is, every invariant polynomial vanishing at $0$ vanishes at $\eta$. By Kempf's rationality theorem \cite[Theorems~6 and~7(c)]{kempf76} (a later version is \cite{kempf78}), applied to the reductive group $\SL_\delta$ over the perfect field $E$, there is a one-parameter subgroup $\lambda$ of $\SL_\delta$ defined over $E$ with $\lambda(t)\eta\to0$ as $t\to0$. Choose a basis $b$ of $E^\delta=U_E$ diagonalizing $\lambda$, $\lambda(t)b_j=t^{y_j}b_j$ with $y_j\in\Z$ and $\sum_jy_j=0$, and let $T=T_{b,y}$, a normalized filtration. Let $(\varphi_1,\dots,\varphi_s)$ be a basis of $F_E$ adapted to the induced filtration $(\wedge^cT)_{F_E}$, with weights $\gamma_1,\dots,\gamma_s$. Then $\varphi_k=\varphi_k^\circ+(\text{a combination of the }b_S\text{ with }y_S>\gamma_k)$, where $\varphi_k^\circ\ne0$ is a combination of the $b_S$ with $y_S=\gamma_k$, and the $\varphi_k^\circ$ are linearly independent (their classes form a basis of the graded space of the induced filtration, which embeds into that of $\wedge^cT$). Hence $\varphi_1\wedge\dots\wedge\varphi_s$, a nonzero multiple of $\eta$, is the sum of $\varphi_1^\circ\wedge\dots\wedge\varphi_s^\circ\ne0$, on which $\lambda(t)$ acts by $t^{\sum_k\gamma_k}$, and of vectors of higher weights. So $\lambda(t)\eta\to0$ forces $\wt((\wedge^cT)_{F_E})=\sum_k\gamma_k>0$, and $F$ is numerically unstable. Therefore, if $F$ is numerically semistable, some homogeneous invariant $p_0$ of positive degree on $\wedge^s(\wedge^c\bar E^\delta)$ has $p_0(\eta)\ne0$, and $p(A)=p_0(Af_1\wedge\dots\wedge Af_s)$ is as required; it is invariant under $\SL_s(\bar E)\times\SL_\delta(\bar E)$, hence under $\SL_s(\C)\times\SL_\delta(\C)$ by density.

(b) Let $T=T_{b,y}$ be normalized with $\wt((\wedge^cT)_{F_E})>0$. For fixed $b$ this weight is a continuous function of $y\in\Delta=\{\sum_jy_j=0\}$: it is $\binom{\delta-1}{c-1}\sum_jy_j$ minus the weight on $Q_E$, a maximum of finitely many linear functions by Lemma~\ref{lem:greedy}. So we may replace $y$ by a nearby rational point of $\Delta$ and then by an integral multiple, and assume that $y\in\Z^\delta$ and that $\Gamma=\wt((\wedge^cT)_{F_E})>0$ is divisible by $s$. Let $\lambda(t)\in\SL_\delta(E)$ act by $t^{y_j}$ on $b_j$, and let $(\varphi_k)$, $\gamma_k$ and $\varphi_k^\circ$ be as in~(a), so that $\Gamma=\sum_k\gamma_k$. Compute $A_F$ in the bases $b$ of $U_E$ and $(\varphi_k)$ of $F_E$, and let $h(t)=\operatorname{diag}(t^{\gamma_k-\Gamma/s})\in\SL_s(E)$. The $k$-th column of $(h(t),\lambda(t))\cdot A_F$ is $t^{-(\gamma_k-\Gamma/s)}\wedge^c\lambda(t)\varphi_k=t^{\Gamma/s}\bigl(\varphi_k^\circ+O(t)\bigr)$, which tends to $0$ as $t\to0$. For a homogeneous invariant $p$ of positive degree, $p(A_F)=p((h(t),\lambda(t))\cdot A_F)\to p(0)=0$.
\end{proof}

\begin{lemma}[invariant inequality]\label{lem:ineq}
Let $p\in\Z[X_s]$ be a nonzero invariant, homogeneous of degree $d\ge1$. For every lattice $U$ of rank $\delta$ over $\cO$ and every saturated $F\subseteq\wedge^cU$ of rank $s$ with $p(A_F)\ne0$,
\[
\frac ds\deg F\ \le\ \frac{cd}\delta\deg U+\meanv\ln|p(A_v)|,
\]
where, for $v\in V$, $A_v\in X_s(E_v)\subseteq X_s(\C)$ is the matrix of $F_v\subseteq\wedge^cU_v$ in orthonormal bases of $F_v$ (induced metric) and of $U_v$. The columns of $A_v$ are orthonormal, so $\|A_v\|^2=s$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:char}, $p((k,g)\cdot A)=\det(k)^{-d/s}\det(g)^{cd/\delta}p(A)$ over every field of characteristic~$0$. Fix bases $\mathbf u$ of $U_E$ and $\mathbf f$ of $F_E$, and $A=A_F$. For each place $v$ of $E$ choose bases $\mathbf u^v$ of $U_v$ and $\mathbf f^v$ of $F_v$: bases of the free modules $U\otimes\cO_{\mathfrak p}$ and $F\otimes\cO_{\mathfrak p}$ over the local ring $\cO_{\mathfrak p}$ if $v=\mathfrak p$ is finite, orthonormal bases if $v\in V$; write $u_j=\sum_i(g_v)_{ij}u^v_i$ and $f_j=\sum_i(k_v)_{ij}f^v_i$. The matrix of the inclusion in the local bases is $A_v=(k_v,g_v)\cdot A$, so
\[
\ln|p(A_v)|_v=-\tfrac ds\ln|\det k_v|_v+\tfrac{cd}\delta\ln|\det g_v|_v+\ln|p(A)|_v.
\]
By \cite[Definition~10.4]{ant26p1}, applied to the rank-one lattice $\wedge^\delta U=\mathfrak a\cdot u_1\wedge\dots\wedge u_\delta$, we have $v_{\mathfrak p}(\mathfrak a)=-v_{\mathfrak p}(\det g_{\mathfrak p})$ and $\|u_1\wedge\dots\wedge u_\delta\|_v=|\det g_v|_v$ for $v\in V$, so $\deg U=-\frac1N\sum_vn_v\ln|\det g_v|_v$, the sum over all places, with $n_v=[E_v:\R]$ for $v\in V$, $n_{\mathfrak p}=1$ and $|x|_{\mathfrak p}=\Nm(\mathfrak p)^{-v_{\mathfrak p}(x)}$; likewise for $F$ with $k_v$. Summing with these weights and using the product formula for $p(A)\in E^\times$,
\[
\frac1N\sum_{\mathfrak p}\ln|p(A_{\mathfrak p})|_{\mathfrak p}+\meanv\ln|p(A_v)|=\frac ds\deg F-\frac{cd}\delta\deg U.
\]
For finite $\mathfrak p$, $A_{\mathfrak p}$ has entries in $\cO_{\mathfrak p}$ because $F\subseteq\wedge^cU$, and $p$ has integer coefficients, so $|p(A_{\mathfrak p})|_{\mathfrak p}\le1$.
\end{proof}

From now on $\delta=5$ and $c=2$. For skew $5\times5$ matrices $A,B$, viewed as elements of $\wedge^2\C^5$, put $\langle A,B\rangle=\sum_{i<j}a_{ij}\bar b_{ij}=\frac12\tr(AB^*)$ and $|A|^2=\langle A,A\rangle$. We call $A=(A_1,\dots,A_s)\in X_s(\C)$ \emph{orthonormal} if $\langle A_i,A_j\rangle=\delta_{ij}$; the matrices $A_v$ of Lemma~\ref{lem:ineq} are orthonormal.

\paragraph{Two determinants.} For $A=(A_1,\dots,A_s)\in X_s$ let $\omega_j=\sum_{k<l}(A_j)_{kl}u_k\wedge u_l$, with $F=\Z^s$ (basis $f_j$) and $U=\Z^5$ (basis $u_k$).
\begin{itemize}
\item $s=3$: $\kappa_3(A)\colon\wedge^2F\otimes U^\vee\to F\otimes U$, $(f_i\wedge f_j)\otimes\xi\mapsto f_i\otimes\iota_\xi\omega_j-f_j\otimes\iota_\xi\omega_i$, where $\iota$ is the contraction, $\iota_{u_a^\vee}(u_k\wedge u_l)=\delta_{ak}u_l-\delta_{al}u_k$. Both sides have rank $15$; let $P_3(A)=\det\kappa_3(A)$ in the bases $(f_i\wedge f_j)\otimes u_a^\vee$ and $f_i\otimes u_l$ (in fixed orders).
\item $s=4$: let $K\subseteq F^{\otimes3}$ be the module of tensors that are symmetric in the last two factors and have zero cyclic sum, $t+(123)t+(132)t=0$; then $K\otimes\Q\cong\mathbb S_{(2,1)}(\Q^4)$ has dimension $20$, with the basis
$v_{ac}=f_a\otimes f_a\otimes f_c+f_a\otimes f_c\otimes f_a-2f_c\otimes f_a\otimes f_a$ ($a\ne c$, $12$ vectors),
$w_{abc}=f_a\otimes(f_b\otimes f_c+f_c\otimes f_b)-f_b\otimes(f_c\otimes f_a+f_a\otimes f_c)$ and
$w'_{abc}=f_b\otimes(f_c\otimes f_a+f_a\otimes f_c)-f_c\otimes(f_a\otimes f_b+f_b\otimes f_a)$ ($a<b<c$, $8$ vectors)
(they lie in $K$, and they are linearly independent by C4 below). Let $\kappa_4(A)\colon K\to F\otimes\wedge^4U$ be the restriction of $f_a\otimes f_b\otimes f_c\mapsto f_a\otimes(\omega_b\wedge\omega_c)$. Since $\omega\wedge\omega=2\omega^{(2)}$ with $\omega^{(2)}$ integral \cite[proof of Theorem~4(a)]{pei26}, $\kappa_4(v_{ac})=2(f_a\otimes\omega_a\wedge\omega_c-2f_c\otimes\omega_a^{(2)})$, $\kappa_4(w_{abc})=2(f_a\otimes\omega_b\wedge\omega_c-f_b\otimes\omega_c\wedge\omega_a)$, and similarly for $w'_{abc}$. So the matrix of $\kappa_4(A)$ in this basis and the basis $f_a\otimes u_{ijkl}$ has even entries, and $P_4(A)=2^{-20}\det\kappa_4(A)$ lies in $\Z[X_4]$.
\end{itemize}

\begin{lemma}\label{lem:p34}
$P_3\in\Z[X_3]$ and $P_4\in\Z[X_4]$ are nonzero invariants, homogeneous of degrees $15$ and $40$.
\end{lemma}

\begin{proof}
$\kappa_3(A)$ is linear and $\kappa_4(A)$ quadratic in $A$, with integer coefficients. Both are equivariant for the natural actions of $\GL(F)\times\GL(U)$: $\kappa_3((k,g)\cdot A)=(k\otimes g)\circ\kappa_3(A)\circ(\wedge^2k\otimes g^{-\mathsf T})^{-1}$ and $\kappa_4((k,g)\cdot A)=(k\otimes\wedge^4g)\circ\kappa_4(A)\circ\rho_K(k)^{-1}$, with $\rho_K$ the action of $\GL_4$ on $K\otimes\Q$. The operators composed with $\kappa_3(A)$ and $\kappa_4(A)$ have determinants that are characters of $\GL_s\times\GL_5$, trivial on $\SL_s\times\SL_5$. Certificates C1 and C2 give integral points with $\det\kappa_3=12$ and $\det\kappa_4=-2^{20}\cdot1421830896$.
\end{proof}

\begin{lemma}[dense orbits]\label{lem:dense}
\emph{(a)} For $s=1,2$, $\SL_s(\C)\times\SL_5(\C)$ has a dense orbit in $X_s(\C)$; hence every invariant is constant. \emph{(b)} For $s=3,4$, $\GL_s(\C)\times\GL_5(\C)$ has a dense orbit in $X_s(\C)$; hence any two nonzero homogeneous invariants $p_1,p_2$ of positive degrees $d_1,d_2$ satisfy $p_1^{d_2}=\gamma p_2^{d_1}$ for a constant $\gamma\ne0$, and have the same zeros.
\end{lemma}

\begin{proof}
At the points of certificate C3 the differential $(X,Y)\mapsto(XA_j+A_jX^{\mathsf T}-\sum_lY_{lj}A_l)_j$ of the orbit map has rank $10s=\dim X_s$, on $\mathfrak{sl}_5\oplus\mathfrak{sl}_s$ for $s=1,2$ and on $\mathfrak{gl}_5\oplus\mathfrak{gl}_s$ for $s=3,4$; so the orbit is open, hence dense. (a) follows. (b) By Lemma~\ref{lem:char}, which uses only homogeneity and $\SL_s\times\SL_5$-invariance, $p_1^{d_2}$ and $p_2^{d_1}$ transform by the same character of $\GL_s\times\GL_5$. As $p_2\ne0$ it does not vanish on the dense orbit, so $p_1^{d_2}/p_2^{d_1}$ is constant there, hence $p_1^{d_2}=\gamma p_2^{d_1}$, and $\gamma\ne0$ as $p_1\ne0$.
\end{proof}

\paragraph{Fisher's invariants.} For $s=5$, $X_5$ is the space of genus-one models of degree $5$ of \cite{fisher08}: a point $A=(A_1,\dots,A_5)$ is the $5\times5$ alternating matrix $\sum_jA_jw_j$ of linear forms in variables $w_1,\dots,w_5$, and Fisher's group $G_5=\SL_5\times\SL_5$ acts by $\Phi\mapsto g\Phi g^{\mathsf T}$ and by linear substitution of the variables \cite[Section~3, Definition~4.1]{fisher08}, which is our action up to the automorphism $k\mapsto(k^{\mathsf T})^{-1}$ of $\SL_5$. By \cite[Theorem~4.4, Lemmas~4.3 and~4.15]{fisher08} there are invariants $c_4,c_6,\Delta\in\Z[X_5]$, homogeneous of degrees $20$, $30$, $60$, with $c_4^3-c_6^2=1728\Delta$, and the ring of $G_5(\bar K)$-invariant polynomials over a perfect field $K$ of characteristic other than $2,3$ is $K[c_4,c_6]$. With $K=\bar E$ and the remark on rational coefficients above, every invariant is a polynomial in $c_4$ and $c_6$. We call $\Delta(A_F)$ the discriminant of the model attached to $F$; whether it vanishes does not depend on the bases.

\begin{proposition}\label{prop:rank5}
Let $U$ be a lattice of rank $5$ over $\cO$ and $F\subseteq\wedge^2U$ a numerically semistable saturated submodule of rank $s$, $0<s<10$. Then $s\notin\{1,2\}$; if $s=3$, $P_3(A_F)\ne0$; if $s=4$, $P_4(A_F)\ne0$; if $s=5$, $(c_4(A_F),c_6(A_F))\ne(0,0)$. If $s\ge6$, then $F^\perp=(\wedge^2U/F)^\vee\subseteq(\wedge^2U)^\vee\cong\wedge^2(U^\vee)$ is a numerically semistable saturated submodule of rank $10-s$, and $\deg F^\perp=\deg F-4\deg U$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:hm}(a) there is a homogeneous invariant $p$ of positive degree with $p(A_F)\ne0$. For $s\le2$ this contradicts Lemma~\ref{lem:dense}(a). For $s=3,4$, Lemma~\ref{lem:dense}(b) applied to $p$ and $P_s$ (Lemma~\ref{lem:p34}) gives $P_s(A_F)\ne0$. For $s=5$, $p$ is a polynomial in $c_4,c_6$ without constant term, so $c_4$ and $c_6$ do not both vanish at $A_F$.

Let $s\ge6$. The submodule $F^\perp$ of $(\wedge^2U)^\vee$ is saturated, and its induced metric is the dual of the quotient metric of $\wedge^2U/F$, by (Duality) of \cite[Lemma~10.5]{ant26p1}; so $\deg F^\perp=-\deg(\wedge^2U/F)=\deg F-\deg\wedge^2U=\deg F-4\deg U$, and $(\wedge^2U)^\vee\cong\wedge^2(U^\vee)$ isometrically \cite[Lemma~8(a)]{pei26}. Let $T=T_{b,y}$ be a normalized filtration of $U_E$ and $T^\vee=T_{b^\vee,-y}$ the filtration of $U_E^\vee$ given by the dual basis; every normalized filtration of $U_E^\vee$ arises in this way. The filtration $\wedge^2(T^\vee)$ has the adapted basis $b_S^\vee$ with weights $-y_S$, so its step of index $\gamma$ is the annihilator of $(\wedge^2T)^{>-\gamma}$, and its intersection with $F_E^\perp=(W_E/F_E)^\vee$ is the annihilator of $q((\wedge^2T)^{>-\gamma})$. Hence the weights of $(\wedge^2T^\vee)_{F^\perp_E}$ are the negatives of those of $(\wedge^2T)_{Q_E}$, $Q=\wedge^2U/F$, and $\wt((\wedge^2T^\vee)_{F^\perp_E})=-\wt((\wedge^2T)_{Q_E})$. So $F$ is numerically unstable if and only if $F^\perp$ is.
\end{proof}

\section{Bounds at orthonormal frames}\label{sec:bounds}

\begin{lemma}[$s=3$]\label{lem:b3}
If $A\in X_3(\C)$ is orthonormal, then $|P_3(A)|\le(4/5)^{15/2}$.
\end{lemma}

\begin{proof}
The bases used for $P_3$ are orthonormal for the standard Hermitian structures, so $|P_3(A)|$ is the product of the singular values $\sigma_1,\dots,\sigma_{15}$ of $\kappa_3(A)$, and by the inequality of arithmetic and geometric means $|P_3(A)|\le(\frac1{15}\sum_k\sigma_k^2)^{15/2}=(\|\kappa_3(A)\|_{\mathrm{HS}}^2/15)^{15/2}$. For $\omega\in\wedge^2\C^5$ with matrix $A$, $\sum_a|\iota_{u_a^\vee}\omega|^2=\sum_{a,l}|A_{al}|^2=2|A|^2$. As $f_i\otimes x$ and $f_j\otimes y$ are orthogonal for $i\ne j$,
\[
\|\kappa_3(A)\|_{\mathrm{HS}}^2=\sum_{i<j}\sum_a\bigl(|\iota_{u_a^\vee}\omega_j|^2+|\iota_{u_a^\vee}\omega_i|^2\bigr)=\sum_{i<j}(2+2)=12.\qedhere
\]
\end{proof}

\begin{lemma}[$s=4$]\label{lem:b4}
\emph{(a)} For $A,B\in\wedge^2\C^5$, $|A\wedge B|^2=|A|^2|B|^2+|\langle A,B\rangle|^2-\tr(AA^*BB^*)$.
\emph{(b)} If $A\in X_4(\C)$ is orthonormal, then $\sum_{a,c}|A_a\wedge A_c|^2\le\frac{36}5$.
\emph{(c)} For such $A$, $|P_4(A)|\le\frac{6^6\cdot12^2}{2^{20}}\bigl(\frac{18}{25}\bigr)^{10}=0.2398\ldots<1$.
\end{lemma}

\begin{proof}
(a) $A\wedge B=\sum_{i<j<k<l}c_{ijkl}u_i\wedge u_j\wedge u_k\wedge u_l$ with
\[
c_{ijkl}=a_{ij}b_{kl}-a_{ik}b_{jl}+a_{il}b_{jk}+a_{jk}b_{il}-a_{jl}b_{ik}+a_{kl}b_{ij},
\]
which is alternating in $(i,j,k,l)$; so $|A\wedge B|^2=\frac1{24}\sum_{i,j,k,l}|c_{ijkl}|^2$. Expand $|c|^2$ into $36$ products and sum over all indices. Each of the $6$ squares gives $\sum|a_{ij}|^2|b_{kl}|^2=4|A|^2|B|^2$. Each of the $6$ ordered pairs of complementary terms (such as $a_{ij}b_{kl}$ and $a_{kl}b_{ij}$, which have equal signs) gives $|\sum a_{ij}\bar b_{ij}|^2=4|\langle A,B\rangle|^2$. Each of the remaining $24$ ordered pairs gives $-\tr(AA^*BB^*)$: for instance $\sum a_{ij}b_{kl}\cdot(-\bar a_{ik}\bar b_{jl})=-\sum_{j,k}(A^{\mathsf T}\bar A)_{jk}(BB^*)_{kj}$, and $A^{\mathsf T}\bar A=AA^*$ for skew $A$; the others follow by renaming indices, as $c$ is alternating.

(b) By (a), $\sum_{a,c}|A_a\wedge A_c|^2=\sum_{a,c}(1+\delta_{ac})-\tr(S^2)=20-\tr(S^2)$, where $S=\sum_aA_aA_a^*$ is positive semidefinite Hermitian with $\tr S=\sum_a2|A_a|^2=8$. So $\tr(S^2)\ge(\tr S)^2/5=\frac{64}5$.

(c) Let $m\colon\C^4\otimes\C^4\to\wedge^4\C^5$, $m(f_b\otimes f_c)=\omega_b\wedge\omega_c$, and $N=1\otimes m^*m$ on $(\C^4)^{\otimes3}$; $m$ is symmetric, so $N=N(23)=(23)N$. The orthogonal projector onto $K_\C=K\otimes\C$ is $\Pi=\frac12(1+(23))-\Pi_{\mathrm{sym}}$, with $\Pi_{\mathrm{sym}}=\frac16\sum_{\sigma\in S_3}\sigma$ the projector onto symmetric tensors ($K_\C$ is the orthogonal complement of the symmetric tensors in the $(23)$-invariant tensors). Hence $\|\kappa_4(A)\|_{\mathrm{HS}}^2$, for orthonormal bases of $K_\C$ and of the target, is $\tr(N\Pi)=\tr N-\frac16\sum_\sigma\tr(N\sigma)$. With $M=m^*m$ and $\Sigma_0=\tr M=\sum_{a,c}|A_a\wedge A_c|^2$: $\tr N=\tr(N(23))=4\Sigma_0$, and $\tr(N\sigma)=\Sigma_0$ for the other four $\sigma$ (for example $\tr(N(12))=\sum_{a,b,c}\langle f_a\otimes f_b\otimes f_c,N\,f_b\otimes f_a\otimes f_c\rangle=\sum_{a,c}\langle f_a\otimes f_c,M\,f_a\otimes f_c\rangle$). So $\|\kappa_4(A)\|_{\mathrm{HS}}^2=4\Sigma_0-2\Sigma_0=2\Sigma_0\le\frac{72}5$ by (b), and, as in Lemma~\ref{lem:b3}, the absolute value of the determinant of $\kappa_4(A)$ in orthonormal bases is at most $(\frac{72/5}{20})^{10}=(\frac{18}{25})^{10}$. The basis $v_{ac},w_{abc},w'_{abc}$ of $K_\Q$ has Gram determinant $(6^6\cdot12^2)^2$ (the $v_{ac}$ are pairwise orthogonal of squared norm $6$ and orthogonal to the $w$'s, and for each $a<b<c$ the pair $w_{abc},w'_{abc}$ has Gram matrix $\bigl(\begin{smallmatrix}4&-2\\-2&4\end{smallmatrix}\bigr)$; certificate C4). So $|\det\kappa_4(A)|$ in the basis used for $P_4$ is $6^6\cdot12^2$ times the determinant in orthonormal bases.
\end{proof}

For $s=5$ we compare with the Hesse family. Index the bases of $F=\Z^5$ and $U=\Z^5$ by $\Z/5\Z$. For $(a,b)\in\C^2$ let $x(a,b)\in X_5(\C)$ be given by $x(a,b)f_i=a\,u_{i+1}\wedge u_{i-1}+b\,u_{i+2}\wedge u_{i-2}$; this is the Hesse family of \cite[Section~4]{fisher13}. By \cite[Section~4, equation~(8)]{fisher13}, the invariants of \cite{fisher08} restrict to
\begin{align*}
c_4(x(a,b))&=a^{20}+228a^{15}b^5+494a^{10}b^{10}-228a^5b^{15}+b^{20},\\
c_6(x(a,b))&=-a^{30}+522a^{25}b^5+10005a^{20}b^{10}+10005a^{10}b^{20}-522a^5b^{25}-b^{30},
\end{align*}
and $c_4^3-c_6^2=1728D^5$ on the family, with $D(a,b)=ab(a^{10}-11a^5b^5-b^{10})$ (also certificate C5); so $\Delta(x(a,b))=D(a,b)^5$.

\begin{lemma}[$s=5$]\label{lem:b5}
Let $A\in X_5(\C)$ with $\|A\|^2\le5$. Then $|\Delta(A)|\le(43/64)^5$, and $|c_4(A)|\le1$ if $\Delta(A)=0$.
\end{lemma}

\begin{proof}
Let $G=\SL_5(\C)\times\SL_5(\C)$; the norm of $X_5(\C)$ is invariant under $\mathrm{SU}(5)\times\mathrm{SU}(5)$.

\emph{(i) Hesse points are minimal.} Write $x=x(a,b)=(A_i)_{i\in\Z/5}$ and $\lambda=|a|^2+|b|^2$. The ten pairs $\{i+1,i-1\}$ and $\{i+2,i-2\}$, $i\in\Z/5$, are distinct, so $\langle A_i,A_j\rangle=\lambda\delta_{ij}$, and $A_iA_i^*=|a|^2(E_{i+1,i+1}+E_{i-1,i-1})+|b|^2(E_{i+2,i+2}+E_{i-2,i-2})$, so $\sum_iA_iA_i^*=2\lambda I$. For traceless Hermitian $X,Y$, the derivative at $t=0$ of $\|(\exp(tY),\exp(tX))\cdot x\|^2$ is
\[
2\operatorname{Re}\Bigl[\sum_i\langle XA_i+A_iX^{\mathsf T},A_i\rangle-\sum_{i,l}Y_{li}\langle A_l,A_i\rangle\Bigr]=2\operatorname{Re}\Bigl[\tr\Bigl(X\sum_iA_iA_i^*\Bigr)-\lambda\tr Y\Bigr]=0,
\]
using $\langle XA+AX^{\mathsf T},A\rangle=\tr(XAA^*)$ for skew $A$; for skew-Hermitian $X,Y$ the derivative vanishes by unitary invariance. So the identity is a critical point of $g\mapsto\|g\cdot x\|^2$ on $G$, and by the Kempf--Ness theorem \cite{kn79} the orbit $G\cdot x$ is closed and $\|x\|=\min_{g\in G}\|g\cdot x\|$. Also $\|x(a,b)\|^2=5\lambda$.

\emph{(ii) Comparison.} Suppose $(c_4(A),c_6(A))\ne(0,0)$. The forms $c_4(x(a,b))$, $c_6(x(a,b))$ have no common zero in $\C^2\setminus\{0\}$: at $b=0$, $c_4=a^{20}$, and for $b\ne0$ they are $b^{20}h_4(z)$ and $b^{30}h_6(z)$, where $z=(a/b)^5$ and $h_4,h_6$ are the polynomials of certificate C5, whose resultant is nonzero. So $(a,b)\mapsto(c_4,c_6)(x(a,b))$ is a finite, hence surjective, map $\C^2\to\C^2$; choose $(a,b)$ with $c_4(x(a,b))=c_4(A)$ and $c_6(x(a,b))=c_6(A)$. Let $Z$ be the closure of $G\cdot A$ and $z\in Z$ a point of minimal norm; then $\|z\|\le\|A\|$, and $z$ minimizes the norm on $G\cdot z\subseteq Z$, so $G\cdot z$ is closed by \cite{kn79}. All invariants are polynomials in $c_4,c_6$ and are constant on $Z$, so they agree on the closed orbits $G\cdot z$ and $G\cdot x(a,b)$, which therefore coincide, as closed orbits of a reductive group acting on an affine space are separated by invariants \cite[Chapter~1, Section~2]{mfk94}. By (i), $\|x(a,b)\|\le\|z\|\le\|A\|$, that is, $|a|^2+|b|^2\le1$.

\emph{(iii) Bounds.} $\Delta(A)=\Delta(x(a,b))=D(a,b)^5$, and with $\rho=|a|^2$, $\sigma=|b|^2$, $\rho+\sigma\le1$:
\[
|D(a,b)|\le(\rho\sigma)^{1/2}\bigl(\rho^5+\sigma^5+11(\rho\sigma)^{5/2}\bigr)\le\tfrac12\bigl(1+\tfrac{11}{32}\bigr)=\tfrac{43}{64}.
\]
If $\Delta(A)=0$, then $D(a,b)=0$. If $ab=0$, $c_4(x(a,b))$ is $a^{20}$ or $b^{20}$. Otherwise $z=(a/b)^5$ satisfies $z^2-11z-1=0$, so $z\in\{\phi^5,-\phi^{-5}\}$ with $\phi=(1+\sqrt5)/2$, and $c_4(x(a,b))=b^{20}h_4(z)=3125z^2b^{20}$ (certificate C5: $h_4(z)\equiv3125z^2$ modulo $z^2-11z-1$). As $1+\phi^2=\sqrt5\,\phi$ and $1+\phi^{-2}=\sqrt5/\phi$, in both cases $3125|z|^2=(1+|z|^{2/5})^{10}$, so $|c_4(x(a,b))|=(|a|^2+|b|^2)^{10}$. In all cases $|c_4(A)|=|c_4(x(a,b))|=(|a|^2+|b|^2)^{10}\le1$. Finally, if $c_4(A)=c_6(A)=0$, then $\Delta(A)=0=c_4(A)$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:gi} and~\ref{thm:main} and Corollary~\ref{cor:slopes}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:gi}]
(a) For $s\in\{1,2\}$ this is Proposition~\ref{prop:rank5}. For $s\in\{8,9\}$, if $F$ were numerically semistable, then by Proposition~\ref{prop:rank5} $F^\perp$ would be a numerically semistable saturated submodule of rank $2$ or $1$ of $\wedge^2(U^\vee)$, which the case $s\in\{1,2\}$ for $U^\vee$ excludes.

(b) By Proposition~\ref{prop:rank5}, $P_3(A_F)\ne0$. Lemma~\ref{lem:ineq} with $p=P_3$ ($d=15$, $s=3$) gives $5\deg F\le6\deg U+\meanv\ln|P_3(A_v)|$, and Lemma~\ref{lem:b3} bounds the last term by $-\frac{15}2\ln\frac54$.

(c) Likewise with $p=P_4$ ($d=40$): $10\deg F\le16\deg U+\ln\frac{6^6\cdot12^2}{2^{20}}-10\ln\frac{25}{18}$ by Lemma~\ref{lem:b4}(c).

(d) By Proposition~\ref{prop:rank5}, $(c_4,c_6)(A_F)\ne(0,0)$. If $\Delta(A_F)\ne0$, Lemma~\ref{lem:ineq} with $p=\Delta$ ($d=60$) gives $12\deg F\le24\deg U+\meanv\ln|\Delta(A_v)|\le24\deg U+5\ln\frac{43}{64}$ by Lemma~\ref{lem:b5}, as $\|A_v\|^2=5$. If $\Delta(A_F)=0$, then $c_4(A_F)\ne0$ (as $c_4^3=c_6^2$ there), $\Delta(A_v)=0$ for all $v$ ($\Delta(A_v)$ is a nonzero multiple of $\Delta(A_F)$, by Lemma~\ref{lem:char}), and Lemma~\ref{lem:ineq} with $p=c_4$ ($d=20$) and Lemma~\ref{lem:b5} give $4\deg F\le8\deg U$.

(e) By Proposition~\ref{prop:rank5}, $F^\perp\subseteq\wedge^2(U^\vee)$ is numerically semistable of rank $s'=10-s\in\{3,4\}$. By (b) and (c) for the lattice $U^\vee$, $\deg F^\perp\le-\frac{2s'}5\deg U-\kappa_{s'}$, and $\deg F=\deg F^\perp+4\deg U\le\frac{2s}5\deg U-\kappa_{s'}$.

\emph{Equality in (d).} Let $E=\Q$, $U=\Z^5$ with the standard metric, and index its basis by $\Z/5\Z$; the pentagon $F=\bigoplus_i\Z\,u_{i+2}\wedge u_{i+3}$ is saturated, with an orthonormal basis, so $\deg F=0=2\deg U$. In these bases $A_F=x(0,1)$, and $c_4(x(0,1))=1\ne0$. By Lemma~\ref{lem:hm}(b), $F$ is numerically semistable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(H$_{<5}$) holds by \cite[Proposition~11]{pei26}. For (GI$_{5,2}$), let $U$ have rank $5$ and $F\subseteq\wedge^2U$ be numerically semistable of rank $s$, $0<s<10$; by Theorem~\ref{thm:gi}, $s\in\{3,\dots,7\}$ and $\deg F\le\frac{2s}5\deg U$. Proposition~\ref{prop:red} gives the semistability of $\wedge^2U$ for semistable $U$ of rank $5$. By \cite[Lemma~8(b)]{pei26}, $\wedge^3U\cong(\wedge^2U)^\vee\otimes\wedge^5U$ isometrically; the dual of a semistable lattice is semistable, and so is its tensor product with a lattice of rank one \cite[Lemma~7(a),(b)]{pei26}. The slopes are $2\mu(U)$ and $3\mu(U)$ by (Tensor products) and (Duality) of \cite[Lemma~10.5]{ant26p1}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:slopes}]
By Theorem~\ref{thm:main} and \cite[Proposition~11]{pei26}, $D(r,e)=0$ for all $r\le5$ and $0\le e\le r$. (a) is \cite[Corollary~2]{pei26} ((i)$\Rightarrow$(ii)) with $\delta=5$. (b) Let $\Gamma_i$ be the canonical quotients of $U$, of ranks $r_i\le5$. By \cite[Proposition~14]{pei26}, $\mumax(\wedge^cU)\le\max\sum_i(e_i\mu(\Gamma_i)+D(r_i,e_i))$ over $0\le e_i\le r_i$ with $\sum_ie_i=c$, which is at most $p_U(c)$ by \cite[Lemma~7(c)]{pei26}; the reverse inequality is \cite[Theorem~1]{pei26}. Then $\mumax(L_\nu(U))\le\sum_ga_g\mumax(\wedge^gU)=p_U(\nu)$ by \cite[Theorem~3(a)]{pei26}, with equality in the stated case by the lower bound of \cite[Theorem~25.1(a)]{ant26p1}, as in \cite[proof of Theorem~3(c)]{pei26}.
\end{proof}

\section{What is open: rank at least six}\label{sec:open}

By Proposition~\ref{prop:red} and induction on $\delta$, an affirmative answer to André's question for exterior powers in rank $\delta$ follows from (GI$_{\delta,c}$) for $2\le c\le\delta-2$, given the answer in smaller ranks; by duality \cite[Lemma~8(b)]{pei26}, $c\le\delta/2$ suffices. By Lemma~\ref{lem:ineq}, (GI$_{\delta,c}$) holds as soon as every numerically semistable $F\subseteq\wedge^cU$ admits an invariant $p\in\Z[X_s]$ with $p(A_F)\ne0$ and $|p|\le1$ on orthonormal frames; for a family $p_k$ of degrees $d_k\to\infty$ it suffices that $\sup|p_k|^{1/d_k}\to1$ on orthonormal frames. For $(\delta,c)=(6,2)$ the first cases are $s=1$ (the Pfaffian, \cite[Theorem~4]{pei26}), $s=2$ (pencils of alternating forms: the invariants of the binary cubic $\Pf(xA_1+yA_2)$) and $s=3$ (nets: the invariants of the plane cubic $\Pf(xA_1+yA_2+zA_3)$, and the determinant of Remark~\ref{rem:rank3}). We have not carried this out.

\begin{remark}[rank three in any rank]\label{rem:rank3}
Let $\delta\ge4$ and $c=2$. The map $\kappa_3(A)\colon\wedge^2F\otimes U^\vee\to F\otimes U$ of Section~\ref{sec:inv}, for $F=\Z^3$ and $U=\Z^\delta$, is square of size $3\delta$, and $P=\det\kappa_3$ is an integral invariant of degree $3\delta$. At orthonormal frames $\|\kappa_3(A)\|_{\mathrm{HS}}^2=12$ as in Lemma~\ref{lem:b3}, so $|P|\le(4/\delta)^{3\delta/2}$, and Lemma~\ref{lem:ineq} gives
\[
\deg F\ \le\ \frac6\delta\deg U-\frac32\ln\frac\delta4
\]
for every saturated $F\subseteq\wedge^2U$ of rank $3$ with $P(A_F)\ne0$. For $\delta=4$ the constant vanishes. For $\delta\ge6$ we have not checked whether every numerically semistable $F$ of rank $3$ has $P(A_F)\ne0$.
\end{remark}

\begin{remark}[the invariant-lattice route]\label{rem:Id}
In \cite[Section~5]{pei26} we suggested adapting the proof of \cite[Theorem~6.2]{chenyuan26}, with the lattice $I_d\subseteq(\wedge^c\Z^\delta)^{\otimes d}$ of $\SL_\delta$-invariants as auxiliary target, and named an estimate $-\mumin(I_d)/d\to0$ as the apparent missing input. We record, without written proofs, what we found about this route. (i) By Schur's lemma the Specht factor of the source cancels, and the route reduces to a lower bound on the minimal slope of the lattice $R_m$ of integral $\SL(U)$-invariant sections of $\mathcal O(m)$ on the Grassmannian of $s$-planes in $\wedge^cU_E$ (Plücker embedding, $L^2$ metrics), $d=sm$. (ii) When all invariants are polynomials in a single invariant $f$, as for $s=3,4$ in Section~\ref{sec:inv}, $R_m$ is spanned by a power of $f$, and the route succeeds if and only if the primitive integral $f$ has sup-norm at most $1$ on orthonormal frames; Lemmas~\ref{lem:b3} and~\ref{lem:b4} are bounds of this kind, and no asymptotic estimate is needed there. (iii) A version with sublattices of $I_d$ fails: for $(\delta,c)=(4,2)$ the line of $S_d$-invariants in $I_d$ is spanned by a primitive vector of norm $6^{1/2}$, $12$, $7200^{1/2}$ for $d=2,4,6$, so its slope divided by $d$ is about $-0.448$, $-0.621$, $-0.740$, although the corresponding inequality holds there (it is the Pfaffian bound \cite[Theorem~4(a)]{pei26}). What matters is the integrality of invariant polynomial functions, not that of invariant tensors.
\end{remark}

\appendix
\section{Certificates}\label{app:cert}

The following finite facts were verified in exact arithmetic (rational Gaussian elimination for ranks and determinants, polynomial arithmetic over $\Q$ for C5). The data below suffice to repeat the computations. Points of $X_s$ are given as lists of skew matrices $A_j$, each by its coefficients on $u_1\wedge u_2,u_1\wedge u_3,u_1\wedge u_4,u_1\wedge u_5,u_2\wedge u_3,u_2\wedge u_4,u_2\wedge u_5,u_3\wedge u_4,u_3\wedge u_5,u_4\wedge u_5$. Bases are ordered lexicographically: $(f_i\wedge f_j)\otimes u_a^\vee$ by $(i,j)$ and then $a$, and $f_i\otimes u_l$ by $i$ and then $l$; for $\kappa_4$, the $v_{ac}$ by $(a,c)$, then for each $a<b<c$ (in order) $w_{abc},w'_{abc}$, and the target basis $f_a\otimes u_{ijkl}$ by $a$ and then $(i,j,k,l)$.

\begin{enumerate}
\item[\textbf{C1.}] At the point
\[\begin{array}{ll}A_1=(1,1,1,0,-1,1,0,-1,0,0),&A_2=(1,-1,1,1,1,0,-1,-1,1,-1),\\ A_3=(1,-1,0,0,-1,1,0,1,1,0)&\end{array}\]
of $X_3$, $\det\kappa_3=12$.
\item[\textbf{C2.}] At the point
\[\begin{array}{ll}A_1=(-1,1,0,1,0,0,-1,1,0,1),&A_2=(0,-1,1,-1,-1,0,0,-1,0,1),\\ A_3=(-1,-1,-1,1,1,-1,-1,0,0,1),&A_4=(0,-1,1,1,0,0,-1,0,0,0)\end{array}\]
of $X_4$, all entries of the matrix of $\kappa_4$ are even, and $\det\kappa_4=-1490897753604096=-2^{20}\cdot1421830896$.
\item[\textbf{C3.}] Ranks of the differential of the orbit map: $s=1$ at $(-1,0,0,-1,0,0,0,1,1,0)$, rank $10$ on $\mathfrak{sl}_5$; $s=2$ at $A_1=(-1,1,-1,0,1,0,-1,1,1,0)$, $A_2=(1,1,0,1,1,0,0,1,-1,-1)$, rank $20$ on $\mathfrak{sl}_5\oplus\mathfrak{sl}_2$; $s=3$ at the point of C1, rank $30$ on $\mathfrak{gl}_5\oplus\mathfrak{gl}_3$; $s=4$ at the point of C2, rank $40$ on $\mathfrak{gl}_5\oplus\mathfrak{gl}_4$.
\item[\textbf{C4.}] The $20$ vectors $v_{ac},w_{abc},w'_{abc}$ in $(\Z^4)^{\otimes3}$ have rank $20$ and Gram determinant $45137758519296=(6^6\cdot12^2)^2$.
\item[\textbf{C5.}] With $h_4(z)=z^4+228z^3+494z^2-228z+1$ and $h_6(z)=-z^6+522z^5+10005z^4+10005z^2-522z-1$: the identity $c_4^3-c_6^2=1728D^5$ holds for the polynomials in $(a,b)$ displayed before Lemma~\ref{lem:b5}; $h_4(z)\equiv3125z^2$ modulo $z^2-11z-1$; the resultant of $h_4$ and $h_6$ is $889892578125000000000000\ne0$; and $c_4(x(1,0))=1$, $c_6(x(1,0))=-1$.
\end{enumerate}

As floating-point sanity checks, not used in the proofs, we evaluated the identity of Lemma~\ref{lem:b4}(a) on random complex pairs, orthogonal and not (relative error below $10^{-14}$), and the identity $\|\kappa_4(A)\|_{\mathrm{HS}}^2=2\Sigma_0$ at a random orthonormal frame; random orthonormal frames gave $|P_3|\le0.0057$ and determinants of $\kappa_4$ in orthonormal bases at most $0.00023$, below the bounds $0.1876$ and $0.0374$ of Lemmas~\ref{lem:b3} and~\ref{lem:b4}; and the Hesse points satisfy $\sum_iA_iA_i^*=2(|a|^2+|b|^2)I$ and $\langle A_i,A_j\rangle=(|a|^2+|b|^2)\delta_{ij}$.

\end{document}